\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[skip=0.75\baselineskip,indent=0pt]{parskip}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{0,56,164}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Long Runs of Square-Root-Smooth Integers},pdfauthor={Samuel Korsky}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\title{Long Runs of Square-Root-Smooth Integers}
\author{Samuel Korsky}
\date{December 2, 2026}

\begin{document}
{\setlength{\parskip}{0pt}\maketitle}

\smallskip

\begin{abstract}
\noindent Erd\H{o}s and Graham asked whether infinitely many pairs of consecutive integers have largest prime factors below their respective square roots. We construct infinitely many $n$ for which $n,n+1,\ldots,n+k$ are all $\sqrt n$-smooth, with $k\sim\sqrt{\log\log n}$ along this sequence.
\end{abstract}

\section{Introduction}
\label{sec:intro}

Let $P^+(m)$ be the largest prime factor of an integer $m\ge2$. In 1980, Erd\H{o}s and Graham~\cite[p.~69]{erdosgraham} asked whether $P^+(m)<\sqrt m$ and $P^+(m+1)<\sqrt{m+1}$ hold for infinitely many $m$. Steinerberger's solution, recorded under Problem~370 in Bloom's catalogue~\cite{bloom}, takes $m=a^2-1$ with $a\ge9$ odd and composite. Each prime dividing $m$ divides one of the even integers $a-1,a+1$, so it is at most $(a+1)/2<\sqrt m$. Each prime dividing $m+1=a^2$ is smaller than $a$.

We strengthen Problem~370 by asking how long a run can be at the common cutoff $\sqrt n$. Call an integer $y$-smooth if all its prime factors are at most $y$. For $n\ge2$, let $L(n)$ be the length of the longest run of $\sqrt n$-smooth integers starting at $n$, with $L(n)=0$ if $P^+(n)>\sqrt n$.

\begin{theorem}\label{thm:main}
For every $0<c<1$ there are infinitely many $n$ such that $P^+(n+j)<\sqrt n$ for every integer $0\le j\le c\sqrt{\log\log n}$. In particular,
\[
\limsup_{n\to\infty}\frac{L(n)}{\sqrt{\log\log n}}\ge1.
\]
\end{theorem}

For short runs, much smaller prime factors are possible. For every fixed $\varepsilon>0$, Schinzel~\cite{schinzel} found infinitely many $m^\varepsilon$-smooth pairs $m,m+1$, and Eggleton and Selfridge~\cite{eggletonselfridge} constructed such runs of up to five terms. Hildebrand's theorem~\cite{hildebrand} gives positive lower density for the pairs. Granville~\cite[\S5.5]{granville} also credits Konyagin with an unpublished construction for arbitrary fixed length and fixed smoothness exponent.

Balog and Wooley~\cite[Theorem~1]{balogwooley} obtained growing runs. For each fixed $u>1$, they found infinitely many $m$ for which the next $\lfloor\log_4 m/\log(3u)\rfloor$ integers are $m^{1/u}$-smooth, where $\log_j$ denotes the $j$-fold iterated natural logarithm. At $u=2$ their bound is $\lfloor\log_4 m/\log 6\rfloor$. Theorem~\ref{thm:main} gives the larger order $\sqrt{\log\log n}$.

\section{Factorization}
\label{sec:factorization}

Eggleton and Selfridge~\cite{eggletonselfridge} used a quadratic substitution to split a cyclotomic factor in their construction for triples. Balog and Wooley~\cite{balogwooley} used the fact that every irreducible factor of $Z^d-1$ over $\mathbb Q$ has degree at most $\varphi(d)$, where $\varphi$ is Euler's totient function. When $d\equiv1\pmod4$, the same degree bound holds for $Z^{2d}-d^d$, a polynomial of twice the degree.

\begin{lemma}\label{lem:factor}
Let $d>1$ be an integer with $d\equiv1\pmod4$. If $M=d(da^2)^d$ for an integer $a\ge2\sqrt d$, then
\[
P^+(M-d)\le\frac12\sqrt{M/d}.
\]
\end{lemma}

\begin{proof}
Write $\zeta_m=e^{2\pi i/m}$ and $K=\mathbb Q(\zeta_d)$. Since $d\equiv1\pmod4$, the quadratic Gauss sum identity~\cite[Theorem~1.1]{murtypathak} gives $\sqrt d=\sum_{h=0}^{d-1}\zeta_d^{\,h^2}\in K$. The field $K$ also contains every $2d$-th root of unity, since for odd $d$ these are the $d$-th roots of unity and their negatives.

The roots of $F(Z)=Z^{2d}-d^d$ are $\sqrt d\,\zeta_{2d}^{\,j}$ for $0\le j<2d$. All lie in $K$ and have absolute value $\sqrt d$. Each monic irreducible factor $f$ of $F$ over $\mathbb Q$ has integer coefficients, and its degree $r$ is at most $[K:\mathbb Q]=\varphi(d)\le d-1$. Thus $a^r f(1/a)$ is an integer. It is the product of $1-a\alpha$ over the roots $\alpha$ of $f$, so its absolute value is at most $(1+a\sqrt d)^r$. Multiplying over all $f$ gives
\[
a^{2d}F(1/a)=1-(da^2)^d.
\]
Every prime dividing $(da^2)^d-1$ therefore divides a nonzero integer of absolute value at most $(1+a\sqrt d)^{d-1} \le \frac{1}{2}(a\sqrt d)^d$. The same is true for all primes dividing $d$, which implies the desired result.
\end{proof}

\section{Constructing the run}
\label{sec:construction}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix a desired run length $r\ge2$. We choose $r$ shifts $d_i$ in an arithmetic progression of common difference $B$ and arrange that a single $M$ has the form required by Lemma~\ref{lem:factor} for every $d_i$. Dividing $M-d_i$ by $B$ will then give consecutive integers.

Set
\[
B=4\prod_{p\le r}p,\qquad d_i=1+iB\quad(1\le i\le r),\qquad Q=\prod_{i=1}^r d_i,
\]
where the first product is over primes. The $d_i$ are all $1$ modulo $4$ and are pairwise coprime. 

The Chinese remainder theorem for the moduli $2,d_1,\ldots,d_r$, whose product is $2Q$, gives even exponents $2Q\le e_j<4Q$ with $e_j\equiv1\pmod{d_j}$ and $e_j\equiv0\pmod{d_i}$ whenever $i\ne j$.

Put $M=\prod_{j=1}^r d_j^{e_j}$. Fix $i$ and write $d=d_i$. Since $d$ is odd, $e_i\equiv d+1\pmod{2d}$, and all the other exponents are multiples of $2d$. Also $e_i\ge2Q>d+1$, so $e_i-d-1$ is a positive multiple of $2d$. Thus $M=d^{d+1}a^{2d}=d(da^2)^d$ for an integer $a$ divisible by $d$. In particular $a\ge d\ge2\sqrt d$, as $d\ge5$.

Since each $d_i\equiv1\pmod B$, we have $M\equiv1\pmod B$. Take $n=(M-d_r)/B$. The run starts at $n$ because
\[
n+j=\frac{M-d_{r-j}}{B}\qquad(0\le j<r).
\]
We have $n\ge M/(2B)$ because $M\ge d_r^2\ge2d_r$. Applying Lemma~\ref{lem:factor} and using $d_i>B$, we obtain
\[
P^+\bigl((M-d_i)/B\bigr)\le P^+(M-d_i)\le\tfrac12\sqrt{M/d_i}<\tfrac12\sqrt{M/B}<\sqrt n.
\]

It remains to express the length $r$ in terms of $n$. The prime number theorem gives $\log B=\log 4+\sum_{p\le r}\log p\sim r$. Since $B<d_i\le(r+1)B$, we have $\log Q=r\log B+O(r\log r)\sim r^2$. Our choice of exponents gives
\[
2Q\log Q\le\log M<4Q\log Q.
\]
As $M/(2B)\le n<M/B$ and $B<Q$, it follows that $\log\log n=\log Q+\log\log Q+O(1)\sim r^2$. Thus $n\to\infty$ and $L(n)\ge r\sim\sqrt{\log\log n}$. For each fixed $0<c<1$, the last offset $k=r-1$ exceeds $c\sqrt{\log\log n}$ for all sufficiently large $r$.
\end{proof}

\end{document}